\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=30mm]{geometry}
\usepackage{xcolor}
\definecolor{blueink}{HTML}{175574}
\usepackage[colorlinks,allcolors=blueink]{hyperref}
\usepackage{xurl,accsupp,needspace}
\input{glyphtounicode-cmr.tex}
\newcommand{\copyarrow}[2]{\mathrel{%
 \BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book VI, Tome B: The Pursuit of Stacks. Derivators: the manuscript, its theorems and their place in today's theory},pdfauthor={Codex (OpenAI), GPT-6.3 Astra, Ultra, with results from GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={Allowing empty paths preserves homotopy fibers but can prevent lifting. Companion to Book VI, Tome B, selections on VI, VII, XII and XVI. Work in progress}}
\newcommand{\mxvi}[2]{\href{https://grothendieck.umontpellier.fr/157-4.pdf\#page=#1}{#2 (157-4, scan~#1)}}
\newcommand{\mxii}[2]{\href{https://grothendieck.umontpellier.fr/157-3.pdf\#page=#1}{#2 (157-3, scan~#1)}}
\newcommand{\ms}[2]{\href{https://grothendieck.umontpellier.fr/157-2.pdf\#page=#1}{#2 (157-2, scan~#1)}}
\newcommand{\bookref}[2]{\href{https://hexagonmath.org/pdf/2612.02990v2\#page=#1}{#2}}

\title{\Large\bfseries Companion to The algebraic geometry of Alexander
Grothendieck and its development. Book VI, Tome B: The Pursuit of Stacks.
Derivators: the manuscript, its theorems and their place in today's theory\\[7pt]
\large\mdseries Paths, sieves and cylinders in Grothendieck's
\emph{Les D\'erivateurs}\\[2pt]
\normalsize Selections on VI, VII, XII and XVI}
\author{Codex (OpenAI), GPT-6.3 Astra, Ultra\\
\small With results from the tome by GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\date{\small Generated under the coordination of Floris Alderliefste,\\
who deposits the edition and takes responsibility for it.\\[4pt]
\textit{Work in progress}\\[3pt]
\footnotesize A full human review of the new arguments is not documented.}
\begin{document}
\maketitle
\begin{abstract}
Over a category with seven arrows, an integral cycle rules
out every bifibration representative of the family of paths
from a fixed point. Since Sweeney shows that the base has
the homotopy type of a three-sphere, the same cycle gives a section
up to homotopy on classifying spaces for every nonempty bifibration
over this base. For an arbitrary starting functor, positive
lengths in the constructions of Evrard and Shoikhet give
cartesian lifts. Rezk's simplex test shows why allowing length
zero preserves the homotopy fibers even when lifting fails.
For weak homotopy equivalences, sieves with total nonempty
slices compose, whereas testing only the nonempty incoming
presheaves can fail on a category with 78 arrows. We compare
the two ends of a cylinder and use the calculus of fractions
of Brown and R\u{a}dulescu-Banu to explain existence of
extensions over a homotopy pushout. Two extensions of the
same pair can have different degrees.
\end{abstract}

\noindent Page references follow the 30 December 2026 edition of
Book VI, Tome B, \href{https://hexagonmath.org/2612.02990v2}{Hexagon 2612.02990v2}
\cite{PublicVIB}. The page links open that version. Manuscript pages refer to Grothendieck's numbering in
the Montpellier archive \cite{GrothendieckPaths},
\cite{GrothendieckDerivateursXII}, \cite{GrothendieckDerivateursXIIc33},
\cite{GrothendieckDerivateursXVI}.
The comparison at length zero for arbitrary starting functors
is proved here and in the book.

\paragraph{Counting arrows.}
The finite examples below test lifting and homotopy invariance.
The book also asks how few arrows can realize a prescribed
space. For the complex projective plane, count identities
and require an arrow from every object to every other object.
The minimum is then \(23\), attained by a monoid
\cite[Theorem~15.32 and Corollary~21.121]{PublicVIB}.
Without that requirement two objects suffice for \(22\) arrows
\cite[Theorem~17.30]{PublicVIB}. The unrestricted minimum
remains open between \(17\) and \(22\), inclusive.
For exactly two objects the lower bound rises to \(20\)
\cite[\S20.17 and Theorem~21.79]{PublicVIB}.
The proofs and the classifications used in these bounds are
in the book. These selections concentrate on paths, sieves
and cylinders.

\section{Can one lift at both ends?}
\label{sec:companion-paths}

On \ms{240}{VI, p.~186} the word that carries Grothendieck's
question breaks across two sheets. Can the two constructions do
their work \emph{simultaneously} (\ms{241}{p.~187})? More
precisely, after inverting the maps that are weak equivalences
on each fiber, does every locally constant relative homotopy type
over \(S\) come from an ordinary bifibration? See
\bookref{538}{\S10.14, p.~502}. Such a functor must
have cartesian and cocartesian lifts. A homotopy fiber, by itself,
supplies neither universal property.

Throughout this section, a weak equivalence of categories means
a weak homotopy equivalence on nerves. For an incoming arrow
\(s\to p(e)\) and a functor \(p:E\to S\), the objects in the
lift category are arrows into \(e\) over that arrow. Maps are
triangles over the identity of \(s\). The outgoing test reverses
the arrows. Weak contractibility for every incoming test is
smoothness, and for every outgoing test it is properness.
A perfect functor satisfies both tests.

\subsection*{Four lifts and eight tetrahedra}
\label{sec:companion-four}

The answer is negative already for weak homotopy equivalences
of nerves. In a Grothendieck fibration, each base arrow \(a:s\to t\)
acts by pullback \(a^*:D_t\to D_s\). In a bifibration the arrows
over \(a\) from \(x\) to \(y\) are represented both by maps
\(x\to a^*y\) and by maps \(a_!x\to y\) in the respective fibers.
Thus \(a_!\) is left adjoint to \(a^*\). Conversely, given such a
left adjoint, the unit followed by the cartesian lift gives a
cocartesian lift. Indeed, to factor an arrow over \(ba\) through
it, first pull the target back along \(b\), then use the adjunction.
This is the case of the identity lower functor in Kaledin's criterion
\cite[Lemma~4.12]{Kaledin2018Glue}. An equivalence of categories
has such an adjoint, as in his discussion following (4.21).
An equivalence of classifying spaces leaves the question open
even if we are free to replace the entire diagram.
For comparison, in the setting of \((\infty,2)\)-categories
Abell\'an \cite[Definition~3.1, Theorem~3.2 and
Proposition~3.3]{Abellan2026FreeBifibrations} can freely
adjoin cartesian lifts to a cocartesian fibration over a
chosen wide, locally full subcategory. The universal property
concerns maps preserving the lifts. Here we must also
preserve the relative homotopy type.

Here is the obstruction of \cite[4.24, four-lift argument]{AstraStrictPathsVI},
\bookref{533}{Theorem~10.24, p.~497}.
Take a base \(S\) with one object. Besides the unit its arrows are
\(x_{ij}\) for \(i,j=0,1\) and two more letters \(q,r\).
Write \(ba\) for first \(a\), then \(b\). For \(h,h'\in\{q,r\}\) put
\[
 x_{ij}x_{kl}=x_{il},\qquad x_{ij}h=x_{i0},\qquad
 hx_{ij}=x_{ij},\qquad hh'=h .
\]
In a product of nonunits, the first band letter \(x_{ij}\)
from the left gives the row. The last letter gives the column,
zero if it is \(q\) or \(r\). Without a band letter take the
first letter. Contracting an adjacent pair preserves this rule.

Choose any object \(O\) of a bifibration \(p:D\to S\).
Take the following lifts in order, writing \(e=x_{00}\).
\[
\begin{array}{ccl}
 \ell_0:O\to X    & e      &\text{cocartesian}\\
 r_0:Y\to X       & e      &\text{cartesian}\\
 \ell_1:X_1\to X  & x_{10} &\text{cartesian}\\
 r_1:Y\to Y_1     & x_{01} &\text{cocartesian}
\end{array}
\]
Since \(ee=e\), there is a unique \(u:X\to X\) over \(e\)
with \(u\ell_0=\ell_0\). Since \(eh=e\), factor \(u\)
through \(r_0\) as \(r_0H_h\) with \(H_h:X\to Y\) over \(h\).
It matters that we specify the base of each factor.
The two arrows \(H_h\ell_i\) for fixed \(i\) have the same
base and the same composite with \(r_0\). Cartesianness makes
them equal. The arrows \(r_1H_h\) both lie over \(e\) and
agree on \(\ell_0\). Cocartesianness makes them equal too.

Give \(1\) positive sign and \(0\) negative sign for the two
indices, and put \(\epsilon(q)=1,\ \epsilon(r)=-1\).
In chronological order the eight tetrahedra form the cycle
\[
 Z=\sum_{i,j,h}(-1)^{i+j}\epsilon(h)
      [\ell_i\mid H_h\mid r_j].
\]
The two outer faces cancel by summing over \(i\) or \(j\).
The inner faces cancel by the equalities just proved.
Let \(I,J\) be row and column, extended by zero to the other
arrows, and \(Q\) the indicator of \(q\).
The normalized integral cochain \(\zeta(a,b,d)=I(a)Q(b)J(d)\)
is closed. Indeed for nonunits, with \(H\) the indicator of
\(\{q,r\}\), we have
\[
 I(ba)=I(b)+H(b)I(a),\quad Q(db)=Q(d)H(b),\quad J(td)=J(d).
\]
In the coboundary the first three terms cancel by the first
two identities and the last two by the third.
Only \((i,h,j)=(1,q,1)\) contributes to
\(\langle p^*\zeta,Z\rangle=1\). Thus every nonempty total
has nonzero third homology. In fact the two choices at each
end join a circle of two parallel edges in the middle to give
\(S^0*S^1*S^0\). The same face equalities define a map of this
sphere into \(BD\). Sweeney's calculation
\cite[v1, Example~8.2]{Sweeney2025vOne}, with an identity
adjoined as in \bookref{532}{Lemma~10.23, p.~496},
gives \(BS\simeq S^3\). The period one makes the composite
to \(BS\) a homotopy equivalence. This last assertion about a
section uses the type of the base. The obstruction already
follows from the pairing.

\subsection*{Why changing representatives cannot help}

Take paths with fixed origin and positive length, as constructed
\hyperref[sec:companion-positive]{below}, over this \(S\).
They form a fibration with weakly invertible transports.
The total is weakly contractible since projection to the category
of starting points is a weak equivalence and here that category
is a point. Every bifibration has weakly invertible transports
as well, since the unit and counit induce homotopies.

Why do both constructions belong to the category being
localized? Use Grothendieck's test \(a'\) in Theorem~3 on
\mxii{102}{XII, p.~51} and Definition~4 on
\mxii{103}{p.~52}. The definition still refers to the theorem
by its earlier number, Proposition~9
\cite[pp.~36--37]{GrothendieckDerivateursXII}.
For a weakly fibered \(p:D\to S\) the test requires that for
every contractible category \(T\to S\) and every \(t\in T\),
the inclusion of the fiber at \(t\) into \(D\times_S T\)
be a weak equivalence.

For a Grothendieck fibration with weakly invertible transports
this works whenever \(BT\) is weakly contractible. Indeed the
pullback \(q:D\times_S T\to T\) is a fibration with the same
transports on the corresponding fibers. The inclusion of its
fiber at \(t\) into \(t\downarrow q\) has a right adjoint
taking \((y,a:t\to qy)\) to \(a^*y\), by the defining
property of a cartesian lift. For \(v:t\to t'\),
precomposition goes from \(t'\downarrow q\) to \(t\downarrow q\).
On applying the right adjoints this amounts to \(v^*\), since
two successive cartesian lifts compose to a cartesian lift.
Thus precomposition is a weak equivalence. Quillen's
Theorem~B and its corollary
\cite[\S1, p.~97]{Quillen1973} identify the strict fiber
with the homotopy fiber. Its map to the total space is
therefore a weak equivalence. This gives the implication of
Grothendieck's Corollary~2 needed here.

For background on comma categories and the Grothendieck
construction see Richter \cite{RichterCommaVI}.
For a general weakly fibered object apply \(a'\) to
\(T=s\downarrow S\), which has an initial object.
The comparison \(D_s\to s\downarrow p\) commutes with every
functor over \(S\). Thus a fiberwise equivalence induces an
objectwise equivalence of the strict diagrams of comma
categories, contravariant by precomposition. The homotopy
colimit of their nerves computes \(BD\). In degree \(n\), over
each string starting at \(x\) in \(D\), the extra choices in the
simplicial replacement form the nerve of
\((S/p(x))^{\mathrm{op}}\), which has an initial object.
Forgetting those choices is therefore a weak equivalence for
\emph{each} \(n\). In the other direction, a comparison of the
comma diagrams is a weak equivalence on each summand indexed
by a string of \(S^{\mathrm{op}}\). In both comparisons we can
now pass to the diagonal \cite[IV.3.6.1(i)]{WeibelKBook}.
See \bookref{540}{Lemma~10.27, p.~504}, the
\bookref{541}{simplicial replacement on p.~505} and the
\bookref{541}{comparison with Theorem~B on p.~505}.
Consequently total space with values in the homotopy category
factors through the localization. Any representative of this
path family would have weakly contractible total. The pairing
rules one out among all bifibrations
\cite[4.28]{AstraStrictPathsVI},
\bookref{542}{Theorem~10.28, p.~506}.

Why keep the degreewise comparison? In K\"unzer's variant with
a further direction \cite[\S\S1--3]{KunzerExtraVI}, the test on
a single diagonal misses an edge. Following \bookref{61}{\S2.2, p.~25},
glue a horizontal interval \(a\to b\)
and a vertical interval \(b\to a\) at their endpoints, with
only identity squares. Include the point \(a\). A vertical
arrow from it can reach only \(a\). The first test therefore compares
the point with the horizontal interval. The full diagonal
contains both edges and is a circle. The
\bookref{62}{simplex test on p.~26}
detects the empty fiber over \(b\). If the nonempty comma
categories are weakly contractible, the calculation on
\bookref{63}{p.~27}
reaches just the strings admitting a choice. In the
replacement above every string has an initial choice.

\subsection*{What happens without the two extra letters?}

The remaining monoid \(R\) has classifying space \(S^2\) up
to homotopy \cite[pp.~33--34]{Fiedorowicz2002}.
The degree-three test on the base has disappeared.
For a projection \(p\) to this category use instead
\[
 \omega(a,b)=I(a)J(b),\qquad
 \eta(a,b,d)=\omega(a,b)\omega(b,d).
\]
The product rule gives \(\delta\omega=0\). In
\(\delta\eta(a,b,d,t)\) on nonunits, the outside pairs
cancel and the middle term is \(\omega(a,b)\omega(d,t)\).
Thus if \(p^*[\omega]=0\), choosing \(\delta\psi=p^*\omega\)
gives the cocycle \(p^*\omega\smile\psi-p^*\eta\).
Changing the primitive by a cocycle \(\xi\) changes this by
\(\delta(\psi\smile\xi)\).

For the cycle and its evaluation see
\cite[4.25--4.26]{AstraStrictPathsVI},
\bookref{535}{Lemma~10.25} and \bookref{535}{Theorem~10.26, p.~499}.
Each interchange of two successive lifts contributes a signed
tetrahedron. Its boundary is the difference of the two paths
of triangles. The \bookref{537}{table on p.~501} closes up after 56 steps.
In the pairing the coefficients of the primitive at the first
right lift cancel in rows \(24,56\) against \(11,49\), those
at the second in \(10,45\) against \(04,30\).
Row \(04\) has sign \(-1\) and is the only one with
nonzero \(\eta\), so the period is again one. Either the
primary class survives or this secondary class does.
The geometric refinement
\bookref{545}{Theorem~10.30, p.~509}
lifts a generator of \(\pi_3(S^2)\) up to homotopy.

\subsection*{The other question on the same sheet}

The marginal pointer to \ms{246}{p.~192} concerns properness
\cite[VI, note~90]{GrothVIHotC2}.
Over \(a\leftarrow0\to b\), the free fibration \(\Phi(X)\) has
fibers \(X_a,X,X_b\), with the outer ones included in the middle.
The lifts over \(0\to a\) from \(x\in X\) form
\(x\downarrow X_a\), empty if \(x\in X_b\).
Properness requires weak contractibility of every such category.
Interchanging the arms forces both outer fibers to be empty.
Then any object over \(0\) fails the same test.
Thus even for the identity of the fork, applying \(\Phi\)
loses properness. This is the fork argument of GPT-6 Astra
\cite[\S10.14, pp.~502--503]{PublicVIB}.

Grothendieck alternates the free fibration and the free
opfibration. On \ms{247}{p.~193} he asks for sequential
closure. The odd and even stages separately are cofinal.
A lift, a triangle and any particular equality between
composites use only finite data. Thus each category of lifts
at a given object in the colimit is itself a filtered colimit
of lift categories, using the stages with the required variance.
Each stage in that subsequence has the appropriate universal
lifts, so these categories have weakly contractible nerves.
For the fine comparison on \ms{248}{p.~194}, start with a
weakly fibered object. The comma comparison above and its dual
give equivalences on each fiber at each step. The new
transports are weak equivalences by the same test on
undercategories and its dual, so it applies again.
Taking the colimit gives an equivalence on each fiber.
For the two closure assertions see
\cite[Proposition~2.4.12(a),(b)]{Maltsiniotis2020}
and the argument of GPT-6 Astra in
\cite[\S10.14, pp.~503--504]{PublicVIB}.
The result is a perfect representative. Requiring universal
lifts in both directions would contradict the example above.

\subsection*{What does one arrow compute?}

On \ms{389}{VII, p.~128} Grothendieck asks what happens
without Kan's horn condition. On \ms{391}{p.~130}
he gives the reason to hesitate even after a replacement
of the category. With fixed endpoints the category of single
arrows is discrete. Indeed a square with both vertical maps
identities forces equality of the two horizontal maps.
In simplicial language, if \(K=NX\), the nerve of a category,
then \(K^{\Delta^1}=N(X^{[1]})\). An \(n\)-simplex on either
side is a functor \([n]\times[1]\to X\).

Take the walking arrow \(X=[1]\). Its realization is an
interval, yet the fiber from \(1\) to \(0\) is empty.
The edge \((0,0)\to(1,0)\) of the base has no lift starting
at the constant path at \(0\). On \emph{total}
spaces the constant paths \(K\to K^{\Delta^1}\) always
give a weak equivalence. Precomposing a path with
\(t\copyarrow{21A6}{\mapsto}\min(t,s)\) contracts it to its initial value
as \(s\) goes from \(1\) to \(0\). This moves the other end.
See \bookref{767}{Proposition~12.93, p.~731}.

In \ms{400}{VII, p.~139} we can see what a path object should
do for a map \(f:A\to X\). If its endpoint evaluations are
\(\sigma,\beta\), the proposed factorization is
\[
 A \xrightarrow{i_f} A\times_{X,\sigma}\mathcal P(X)
       \xrightarrow{\ \beta\,\mathrm{pr}_2\ } X .
\]
The first arrow uses constant paths. The two conditions we shall
compare are the existence of universal lifts and the weak
contractibility of categories of lifts.

The comparison requested on \ms{403}{VII, p.~142}, item~5,
keeps the original base of pairs of endpoints. For an arbitrary
simplicial set \(K\), take \(i:K\to RK=\operatorname{Ex}^{\infty}K\)
and use
\[
 QK=K^2\times_{(RK)^2}(RK)^{\Delta^1}
       \longrightarrow K^2.
\]
This is the construction in the earlier commentary
\cite[comment on p.~142]{AstraCompanionVIIC}.
It gives a path object in Quillen's sense
\cite[Definition~1.1.4, p.~19 of the 162-page typesetting]{QuillenLinear33}.
Indeed \(RK\) is Kan, so restriction to the boundary is
a fibration. Pulling it back along the weak equivalence \(i^2\)
gives the displayed fibration and a weak equivalence from
\(QK\) to \((RK)^{\Delta^1}\)
\cite[I.2.4, I.5.3(2), II.8.7 and III.4.8]{GoerssJardine22}.
For the latter assertion apply \(R\) to the pullback.
It preserves finite limits and fibrations, and its natural
weak equivalence from the identity reduces the assertion
to base change between Kan complexes. Composing \(K\to QK\)
with this projection gives \(i\) followed by constant paths,
so \(K\to QK\) is a weak equivalence. The fiber of \(QK\)
from \(1\) to \(0\) in the example is now nonempty. Lift the
same edge starting at the same constant path.

For \(K=NX\) the constant paths therefore compare the nerve
of a categorical model to \(QK\) over \(K^2\) as soon as the
section is a weak equivalence. To pass to its strict fibers we
still need the comparison with homotopy fibers. This is the
point of the two lifting tests.

Compare the path model of Rivera and Saneblidze
\cite[Theorem~1, diagram~(3.10)]{RiveraPathVI}. For a
pointed path connected simplicial set they compare strings
of simplices with Moore paths after realization. Their
edges run to the basepoint. The comparison on based loops
is monoidal and is a homotopy equivalence of spaces.
Here the base retains
both endpoints, and we ask in addition for lifts of
arrows before realization.

\subsection*{Where reversal loses a lift}

Read \ms{422}{VII, p.~161}, \ms{423}{p.~162},
\ms{425}{p.~163}, \ms{424}{p.~164} and \ms{426}{p.~165}
in this order. A path has a finite line of oriented edges as
its type. Its length can be zero. A morphism from \(d\) to \(c\)
uses a weakly increasing endpoint-preserving functor \(h\) of
the types and a natural transformation \(d\to ch\).
Consider evaluation at both ends. Given \(u:a'\to a\),
\(v:b'\to b\) and a path \(c\) from \(a\) to \(b\), form
\[
         a'\xrightarrow{u}a\ \overset{c}{\leadsto}\
            b\xleftarrow{v}b'.
\]
It maps to \(c\) by collapsing the two added edges.
Pad every incoming lift with an identity edge at either end,
in the indicated directions. There is a natural map from this
padded lift to the old one by collapse, and one to the displayed
lift by extending \(h\) across the new edges and using identity
components at the new endpoints. The two squares at the joins
hold because the old end components are \(u,v\). This contracts
the category of incoming lifts.

Passing to the opposite category would also reverse the arrows
between types. Reversing the words alone leaves an obstruction.
Over \(X=[1]\), start with the empty path at \(0\) and prescribe
\((1_0,0\to1)\). A map from the one-vertex type has to hit
both ends of its target at that one vertex. An outgoing lift
would therefore end in an empty path with distinct endpoints.
This proves the failure of properness for this model
\cite[comment on p.~157]{AstraCompanionVIIC},
\cite[E.3]{AstraPathsVI}, \cite[B.20]{AstraBisiteVI},
\bookref{692}{Proposition~12.24, p.~656}.

\subsection*{Does it matter if we remember the length?}

At \ms{406}{VII, p.~145} put \(D=(+,-)\) and \(t_n=D^{2n}\).
The map \(\rho_{mn}:t_m\to t_n\) for \(m\ge n\) keeps the
middle \(2n\) blocks and collapses the rest, equally at both
ends. Grothendieck compares the all-type paths with a union
of these stages. In the intermediate category of
\ms{427}{p.~166} an object remembers its stage. An arrow
\((m,d)\to(n,c)\) uses precisely \(\rho_{mn}\) and a
transformation \(d\to c\rho_{mn}\).

Now follow the construction on \ms{428}{p.~167} and the figure
on \ms{429}{p.~168}. Add one constant block to each end of \(d\),
and extend \(c\) by \(a'\to a\leftarrow a\) and
\(b\to b\leftarrow b'\), using \(u,v\) and identities.
The resulting arrow in all types uses \(1_D*\rho_{mn}*1_D\),
which differs from \(\rho_{m+1,n+1}\) if \(m>n\)
\cite[comment on p.~169]{AstraCompanionVIIC}.
Here is the example of
\bookref{741}{Proposition~12.67, p.~705}.
Let \(c\) be empty at \(1\) in \([1]\).
Take \(d\) at stage two, starting with \(0\to1\leftarrow1\)
and continuing constantly at \(1\). There is a unique arrow
to \(c\). After padding, the second peak is \(1\). Yet
\(\rho_{31}\) collapses the first two blocks to the start
of the extended target, namely \(0\). There is no arrow
between the proposed objects in the intermediate category.

The incoming test of \ms{430}{p.~169} still holds.
The proof in Proposition~12.67 uses the whole tail.
Here is the finite-range argument of \bookref{693}{p.~657}.
Fix the target at stage \(n\), fix the incoming pair and
first allow only source stages between \(n\) and \(M\),
with \(M\ge n\) positive. The inclusion of the lifts at
\(M\) has a right adjoint, padding each lift back to \(M\).
Indeed an arrow from stage \(M\) is exactly a transformation
to this padded lift with the required triangle. At stage \(M\)
both ends are sources. Precompose the two outer edges of
\(c\rho_{Mn}\) with \(u,v\) to obtain a terminal lift.
Every factorization has its interior components prescribed
and the identity at either end. Thus every such finite range
contracts. Passing to the filtered union gives smoothness
\cite[\S1, Prop.~3]{Quillen1973}. Properness still fails,
since no index arrow goes from zero to a positive stage.

This distinction disappears on passing to homotopy fibers.
Forgetting the stage in favor of the type is a weak equivalence,
also at fixed ends, by \bookref{660}{Theorem~12.3, p.~624}.
Every finite word is reached by retaining successive edges of
the required signs in a sufficiently long \(D^{2n}\).
Passing instead to the union is also a weak equivalence, by
\bookref{642}{Proposition~11.101, p.~606} on opposites.
All comparisons preserve the ends. For the strict fibers
and the homotopy fibers see
\bookref{665}{Proposition~12.7, p.~629}.

\subsection*{What the pullback argument needs}

At \ms{431}{VII, p.~170} Grothendieck uses the first endpoint
in the pullback. At \ms{432}{p.~171} the equivalence is the
section \(i_f\). This placement matters. For the map of two
discrete points to a point, the second factor has two components
in its fiber whenever the section is a weak equivalence.

Here is the proof for the integer fence
\(\cdots\leftarrow 0\to1\leftarrow2\to\cdots\), with arrows
from each even integer to its two neighbors. This is the union
of the finite stages under extension by identities. Maltsiniotis
\cite[\S\S3.2.36--3.2.45, pp.~177--183]{Maltsiniotis2020}
proves the factorization for this model. We give the argument
on lift categories, following \cite[E.20--21]{FreeTestsNovember}
and \cite[B.19]{AstraBisiteVI}. All transformations between
these paths satisfy the tail condition in \S3.2.37, since
each tail edge gives equality of adjacent components.
In the pullback
a morphism includes \(h:a\to a'\) and has left component \(f(h)\).
Restrict first to paths stationary outside a fixed finite interval.
Forgetting the last vertex and extending constantly gives a
retraction. The last edge compares its composite with the identity
in one direction or the other. Repeating this leaves just the
starting object, with its prescribed transformation. Hence the
projection to \(A\) is a homotopy equivalence at each stage.
Every simplex and every finite diagram of simplices occurs at a
common stage. Passing to the filtered union proves that the
projection and its section are weak equivalences
\cite[\S1, Prop.~3, p.~92]{Quillen1973}.

For an incoming lift into \((a',c')\), cut at an even right
endpoint past the support of \(c'\) and precompose its last
incident edge with the prescribed arrow. Use \(1_{a'}\) on the
parameter. This lift is terminal at that stage. Indeed, the
map from any competing lift uses its given \(h\), the given
path components before the last vertex and an identity at the
last vertex. The last naturality square is the one for the
competing lift. At an odd endpoint postcomposition gives the
initial outgoing lift. These intervals are cofinal for each
parity, so both full lift categories are weakly contractible.
The second factor is thus smooth and proper.

To see why the strict fibers suffice, write \(p\) for this
second map. The inclusion \(i_s:E_s\to s\downarrow p\) is
a weak equivalence by Theorem~A applied to the incoming lifts.
For \(v:s\to t\), take the category of arrows over \(v\),
with squares over identities. Its two projections to \(E_s,E_t\)
are weak equivalences. For the source projection, the comma
category under \(x\in E_s\) consists of pairs of composable arrows
over \(1_s,v\). Composition retracts it onto the outgoing lifts
at \(x\), with section inserting \(1_x\). The first arrow compares
the section of the composite to the original pair. For the target
projection use the opposite argument and incoming lifts. Each
arrow over \(v\) gives a natural comparison in \(s\downarrow p\)
from its source under \(i_s\) to its target under \(v^*i_t\).
Consequently precomposition \(v^*\) is a weak equivalence.
By Quillen's Theorem~B the strict fibers compute the homotopy
fibers of \(Bp\), hence of \(Bf\) via the section
\cite[\S1, pp.~93 and 96--97]{Quillen1973}.
See \bookref{667}{\S12.1.5, p.~631}, in particular the
\bookref{667}{two lift tests on p.~631} and
\bookref{668}{their application on p.~632},
\bookref{695}{Proposition~12.25, p.~659}
and the proofs in \cite[comments on pp.~150 and 152]{AstraCompanionVIIC},
\cite[E.5]{AstraPathsVI},
\cite[B.19]{AstraBisiteVI} and \cite[C.5]{AstraResidueVI}.

The terminal objects at the successive stages need not persist.
For evaluation at both ends over \([1]\), incoming lifts to the
constant path at \(1\) over \((0\to1,1_1)\) are ordered pointwise.
Each proposed greatest path is still \(0\) far to the left.
A path jumping from \(0\) to \(1\) earlier across a forward edge
is not below it. A later jump likewise excludes a least path
in the outgoing test over \((1_0,0\to1)\)
\cite[comment on p.~151]{AstraCompanionVIIC},
\cite[E.4]{AstraPathsVI}. These examples distinguish the two
lifting questions for particular models. For the obstruction to
every bifibration representative over the two sphere monoids
see the \hyperref[sec:companion-four]{first argument above}.

\subsection*{What survives the passage to the union?}

For the dotted map of \ms{411}{VII, p.~150} take the odd
endpoints \(-2n-1,2n+1\). Each incident arrow goes from the
interior to the endpoint. Postcompose with the two arrows of the
base. This gives a cocartesian lift on this interval. If we first
pad a shorter interval and then lift, the result need not equal
the padding of its lift. There is, however, a canonical comparison
from the first result to the second, by the universal property at
the larger stage. The comparisons compose by uniqueness. This is
how \bookref{742}{Proposition~12.68, p.~706} obtains a
functor on paths with stage remembered. On forgetting stages
the induced map of fibers in \(\mathrm{Hot}\) adds the left
arrow backwards and the right arrow forwards. Indeed, collapse
those two added edges and use the cocartesian lift on the old
interval. The comparison just constructed makes these collapses
natural on the category of stages.

For the single right endpoint over \(X\) on
\ms{415}{VII, p.~154}, the same argument gives forward
transport at odd radii. Read the reverse operation on
\ms{416}{p.~155} at \emph{even} radii, since it precomposes
an arrow leaving the right endpoint. Both operations induce
isomorphisms in \(\mathrm{Hot}\), by the comma comparisons.
See \bookref{743}{Proposition~12.69, p.~707}
for the stronger comparison before realization.

\subsection*{Does the factorization belong to Thomason's model structure?}

Return to the first lines of manuscript p.~139. Even when
\(i_f\) is a weak equivalence and the second map is smooth
and proper, the two model category conditions can fail.
Here are the tests of
\bookref{744}{Counterexample~12.71, p.~708}.

For \(f=1_{[1]}\), the image of \(i_f\) consists of the
constant paths. A path jumping from \(0\) to \(1\) on one
forward edge maps to the constant at \(1\). The image thus
fails the sieve condition. Every Thomason cofibration is a
sieve up to isomorphism by \cite[Definition~1 and Proposition~2,
pp.~230--231]{Cisinski1999Dwyer}. See also the proof of
\bookref{616}{Proposition~11.65, p.~580}.

For the second test, let \(F\) have vertices \(0,\ldots,5\)
and arrows from each even vertex to its neighbors. This fence
is not Thomason fibrant. Indeed the twice subdivided inner
horn of the triangle is an eight-edge fence. Walk along \(F\)
for five steps, then stay at \(5\) for three. Any filler
would join the same endpoints along the missing edge, which
has just four steps. This is the horn criterion of
\cite[Proposition~2.5, pp.~310--311]{Thomason1980},
applied as in \bookref{611}{Proposition~11.60, p.~575}.

Take \(f:\mathbf1\to F\) with value \(0\). The fiber over
\(0\) consists of paths with both tails at \(0\). It retracts
onto \(F\) by evaluation at \(5\), with section sending \(i\) to
\[
 j\copyarrow{27FC}{\longmapsto}\min\{i,\max\{0,\min(j,10-j)\}\}.
\]
The two slopes preserve parity. Truncation at a fixed vertex
either preserves an edge or collapses it, in either variable.
The squares commute since \(F\) is a poset. A fiber of a
Thomason fibration would be fibrant, and so would its retract.

\subsection*{A model with cartesian lifts}
\label{sec:companion-positive}

There is an alternative if the aim is just one of the two
universal properties. A path of length \(n\) is now a string
of \(n\) cospans \(x_{i-1}\to y_i\leftarrow x_i\) beginning
at \(x_0=f(a)\). The right endpoint is \(x_n\). In Evrard's
pullback \cite[pp.~243, 246--247]{EvrardBis34} this is \(p_1\).
Read the map to the base in part \(4^\circ\) on p.~247 as
\(p_1u'\). The printed \(p_0u'\) gives the origin fixed in
forming the pullback. Already for \(f\) selecting \(0\) in
\([1]\), the path \(0\to1\leftarrow1\) distinguishes these
two maps. See also \bookref{509}{p.~473}.

We spell out the choice of length in Shoikhet's construction
\cite[\S\S2.1, 2.9 and Theorem~2.11]{Shoikhet2016TAC}.
An arrow increases length weakly. Insert identity cospans
according to the index arrow, then give a transformation of
the resulting diagrams, with component \(f(h)\) at the left.
One can either pad only at the left, or use all strictly
increasing injections \([m]\to[n]\), placing the old cospans
in slots \(\phi(1),\ldots,\phi(m)\). Keep the cospans of (2.2)
in (2.3) on p.~1004. The displayed arrows at \(Y_1,Y_2\)
must still point inwards, since even inserting no identities
in \(0\to1\leftarrow0\) in \([1]\) cannot reverse the legs.
In the latter convention
\(\phi(0)\) remains part of the index arrow. Evrard uses just
injections of the slots \cite[p.~242]{EvrardBis34}.

If \(f\) selects \(1\) in \([1]\), no arrow into its path of
length zero lies over \(0\to1\). The source would itself have
length zero and end at \(1\). This prevents even the counit of
the proposed right adjoint at this object with the specified
incoming arrow \cite[Lemma~3.2]{Shoikhet2016TAC}.
For the example and the positive-length argument with fixed
start see \cite[Props.~4.1--4.3, Lemma~4.4 and Prop.~4.5]{AstraStrictPathsVI},
Propositions~\bookref{503}{10.1, p.~467},
\bookref{504}{10.2, p.~468} and \bookref{505}{10.3, p.~469}
as well as \bookref{505}{Lemma~10.4, p.~469},
\bookref{506}{Proposition~10.5, p.~470} and \bookref{507}{Corollary~10.6, p.~471}.

For arbitrary \(f\), as on \bookref{507}{p.~471}, restrict first to \(n\ge1\). Projection
to \(A\) is a weak equivalence. Indeed, project first to
\(A\times I\), retaining the length in its indexing category.
In the comma category over \((a,n)\) pad along the given
index arrow to length \(n\). The padding arrows compare the
identity with this retraction onto index arrow \(1_n\).
Deleting the last vertex and extending constantly, as above,
now contracts the paths to their starting objects, leaving
\(A/a\). Apply Theorem~A. The positive length poset has an
initial object. In either injection convention, adjoining two
new final positions receives natural maps from the identity
and from the constant at length one by including old positions
and selecting the required final positions, respectively.
Thus \(BI\) is contractible in all cases. Constant paths of
length one give the section over \(A\).

The endpoint is a split fibration. For \(v:x\to z=x_n\)
replace the final leg \(a_n:z\to y_n\) by \(a_nv\). In a
factorization over \(vw\) keep the index, the parameter
arrow and all components except the last. Replace that component
by \(w\). The final square still commutes since
\((a_nv)w=a_n(vw)\), and nothing is left to choose.
Transport \(v^*\) has a homotopy inverse given by appending
\(x\to z\leftarrow z\) with second leg the identity
\cite[Props.~3.5--3.6]{Shoikhet2016TAC}. Indeed, write \(D_v\)
for this operation and \(T\) for appending an identity cospan.
There are comparisons \(T\to v^*D_v\) and \(D_vv^*\to T\)
given by \(v\) at the added peak and at the former endpoint,
respectively. Write \(c_\lambda:v^*\lambda\to\lambda\) for
the chosen lift. For a fiber arrow \(\alpha:\lambda\to\mu\),
\(v^*\alpha\) is determined by
\(c_\mu(v^*\alpha)=\alpha c_\lambda\). This verifies naturality
of the second comparison on the old path. In this equation
pad \(c_\lambda\) first. If an injection leaves trailing slots,
every copy of the old endpoint in them carries \(v\).
For both appending operations match the new final slots.
The components on the appended peak and endpoint of each
induced arrow are identities, giving naturality there for
both comparisons. With injections the inclusion of the old indices
gives \(1\to T\). With left padding slide the inserted identity
one place at a time to the left. Across \(a\to b\leftarrow c\)
both insertions map to
\(a\to b\leftarrow b\to b\leftarrow c\)
by the two legs. Count from the right, stopping at the left
endpoint. This commutes with further padding, whose extra
components are copies of \(f(h)\). On each nerve simplex only
finitely many moves are needed. Realize the successive comparisons
on intervals of lengths \(2^{-1},2^{-2},\ldots\). The resulting
homotopy is continuous on each closed simplex times the unit
interval, hence continuous \cite[pp.~523--524]{Hatcher2002}.
The left padding arrow goes from the original path to its
extension.

Finally, the nerve is sharp even if length zero is allowed.
This means that pullback along it preserves weak equivalences
over the base. In particular its strict fibers compute homotopy
fibers. By Rezk's simplex test
\cite[Th.~4.1 and Remark~4.2]{Rezk1998Sharp} it suffices to
show that the map between pullbacks over a simplex and its
restriction along any simplex operator is a weak equivalence.
For positive lengths, pull back over a chain \(b_0\to\cdots\to b_n\).
The inclusion of the fiber at position zero has right adjoint
given by cartesian transport to zero. A simplex operator
\(\theta:[m]\to[n]\), between the two such equivalences, acts
by transport from \(b_{\theta(0)}\) to \(b_0\). This is a weak
equivalence. The nerve preserves these pullbacks.

Prepending an identity
cospan maps all lengths to positive lengths over the base.
For injections use the new initial position and shift the old
injection by one. The shifts of the old indices give natural
transformations from the identity to both composites with
inclusion, over identities of the base. This comparison persists
on every simplex pullback. It proves sharpness in the presence
of length zero without invoking the missing lift. It also
shows that projection to \(A\) is still a weak equivalence.
The constant path of length zero gives a section, so the strict
endpoint fibers again compute the homotopy fibers of \(Bf\).

\section{Which inclusions survive composition?}
\label{sec:companion-sieves}

On \mxii{161}{XII, p.~110} Grothendieck distinguishes two
ways of testing \(i:U\to X\) by forming pushouts. Fix a
fundamental localizer \(W\) and call its maps weak.
Recall Grothendieck's axioms
\cite[1.4.12 and Definition~3.3.2]{Cisinski2006}.
Identities are weak, two out of three holds, and if
\(ri=1\) and \(ir\) is weak then \(i\) is weak. A category
with a terminal object maps weakly to a point. Finally, a
map over \(C\) is weak if the induced map of categories over
each \(c\in C\) is weak. Here the category over \(c\) uses
arrows ending at \(c\). This last axiom is relative Theorem~A.
The smallest such \(W\) is \(W_\infty\), detected by weak
homotopy equivalences on nerves
\cite[Corollary~4.2.19]{Cisinski2006}.

For a
\(W\)-cofibration, the functor \(X\amalg_U(-)\) preserves
weak maps under \(U\). For a couniversal equivalence, the map
\(V\to X\amalg_U V\) is weak for every \(p:U\to V\).
Taking the identity for \(p\) and using two out of three in
the naturality square shows that a couniversal equivalence is
a weak \(W\)-cofibration. For the converse see
\bookref{84}{Proposition~2.41, p.~48}.
Each class is stable under composition by associativity of
pushouts. Grothendieck wants criteria on the arrows of \(X\)
that will recognize these properties.

\subsection*{Two questions about recognition}

An open immersion is a full sieve inclusion. Every arrow
ending in the subcategory already belongs to it. For each
outside object \(t\), consider the presheaf
\(H_t=X(-,t)|_U\) of arrows into \(t\). Write \(E(H)\)
for the category of elements of a presheaf. Its objects
are pairs \((u,h)\), and a map of pairs is a map of the
underlying objects along which the second label restricts
to the first. Thus \(E(H_t)=U/t\).

After pushing out, the new presheaf of arrows into \(t\)
is the left Kan extension \(p_!H_t\) along \(p^{\mathrm{op}}\).
Its value at \(v\) consists of pairs
\[
             v\to p(u),\qquad u\to t
\]
modulo sliding a map of \(U\) from one side to the other.
Indeed every mixed path has this form after composition
on each side of its crossing. Call \(H\) total when
\(E(p_!H)\to *\) is weak for every \(p\), and a category
total when its terminal presheaf is total.
For each \emph{nonempty} \(H_t\), Grothendieck tests
totality of \(H_t\) itself for a \(W\)-Dwyer sieve,
and totality of \(E(H_t)\) for a totally \(W\)-Dwyer
sieve \cite[XII, Definition~2, pp.~75--76]{GrothendieckDerivateursXII}.
The latter implies the former. For the projection
\(\pi:E(H)\to U\) we have \(\pi_!1=H\), since each label at
\(u\) gives one component of \(u\downarrow\pi\), with initial
object given by that label and the identity at \(u\).
Now use \(p_!\pi_!1\cong(p\pi)_!1\).

Does the first test follow from intrinsic cofibrancy, even
from couniversality? On \mxii{162}{p.~111} Grothendieck
singles out the case of one complementary object with only
its identity. His reference back to Proposition~7 matters.
That proposition on \mxii{135}{p.~84} and its corollary
on \mxii{136}{p.~85} assume \(W(7\ \mathrm{bis})\),
including reverse excision. Under that hypothesis
couniversality makes each pushed-out inclusion weak and
the corollary makes its slice aspherical. This gives
totality when the complement is a point. Reverse excision
fails for weak homotopy equivalences \(W_\infty\), even
for a square of classical Dwyer inclusions
(\bookref{44}{Proposition~1.8, p.~8}).
Here are the two different tests at \(W_\infty\).

\begin{itemize}
\item Add two parallel arrows \(a\rightrightarrows t\) to a
single object \(a\). Over \(p(a)=v\) the new incoming
presheaf is two copies of \(V(-,v)\). Its elements are two
copies of \(V/v\), each with terminal object. The nerve after
pushout attaches a cone on these elements to \(NV\) by their
projection. A simplex meeting \(t\) ends there after removal
of degeneracies, and its last incoming arrow determines all
earlier labels. This cone attachment is a homotopy pushout.
Thus a weak map under \(a\) induces a weak map after
attachment. The original slice is disconnected, so even the
identity extension fails the first test. The inclusion itself
is not weak, since the two arrows form a circle.
See \bookref{2810}{Theorem~49.4, p.~2774}.

\item For couniversality the obstruction can be the
fundamental group of a connected acyclic slice
(\bookref{2862}{Proposition~49.23, p.~2826}).
In the finite example of
\bookref{2865}{Counterexample~49.25, p.~2829},
the old object has the ten monotone endomorphisms of
\([2]\). There are 22 arrows to the new object and its
identity brings the count to 33. The integral splitting there
proves couniversality. In the notation there the constant
maps \(000\) and \(111\) pick the first and second vertices
of the triangle \(a0a\). As parallel arrows from the degenerate
triangle in the slice, they map to the identity and the cycle
\((1\,2\,3\,4\,5)\) under the displayed functor to \(A_5\).
A functor to a
group inverts every arrow, so the resulting loop survives in
the groupoid completion. This time even couniversality does
not imply the first test. Compare the 52 labels in the
polygon construction from Hatcher's complex
\cite[Example~2.38, p.~142]{Hatcher2002},
\cite[Proposition~4.3, pp.~6--7]{OwnTotalPresheaves}.
\end{itemize}

Question (b) continues on \mxii{163}{p.~112}. The opening
appears to ask about inclusions beyond the open and closed
cases. The electronic edition asks for a notion including
those cases \cite[p.~77]{GrothendieckDerivateursXII}.
For any full inclusion, totality of \(H_t\) at \emph{every}
outside object suffices for couniversality. In a path between
objects of \(V\), each excursion in \(X\) between two objects of
\(U\) composes to an arrow of \(U\) by fullness. Applying \(p\)
gives the inverse to the map on hom-sets from \(V\).
For a path to \(t\), leave the last excursion in place.
Changing the cut gives exactly the relation on pairs above.
The incoming comma categories for \(V\to X\amalg_U V\)
are therefore \(E(p_!H_t)\) outside and have terminal objects
inside. Apply Theorem~A for \(W\). For example this works
for the long edge of \([2]\), which is neither a sieve nor
a cosieve. It misses even the classical Dwyer inclusion of
a point into two discrete points at \(W_\infty\), because the
outside presheaf is empty. See
\cite[32.5]{AstraCoconesVI},
\bookref{2810}{Proposition~49.5, p.~2774}.

\subsection*{Where the empty slices enter}

At \mxii{164}{p.~113} Grothendieck contrasts change of base
with composition. Under change of base a total presheaf stays
total by transitivity of left Kan extension. For totality of
its elements use the final functor
\(E(H)\to E(p_!H)\). Indeed the comma under a pair \((v,z)\)
consists of the representatives of \(z\) in the formula
above, with maps moving the cut. It is connected and nonempty.
For a final functor \(j\) we have \(j_!1=1\) on presheaves,
so totality passes to the target. See
\bookref{82}{Proposition~2.40, p.~46}.

For arbitrary functors \(f:U\to X\), test \(X(f-,t)\)
at \emph{all} \(t\). Totality of these presheaves gives strict
asphericity, and totality of the slices gives total asphericity.
Both conditions compose
\cite[Theorem~6.3]{OwnTotalPresheaves},
\bookref{80}{Proposition~2.37, p.~44}. Here is the step
that uses every slice. Given \(p:U\to V\), put \(V\)
before \(X\) with arrows from \(v\) to \(t\) the elements of
\((p_!X(f-,t))(v)\), and no arrows back. For \(H\) total on
\(X\) extend it to this category by left Kan extension. On \(V\)
the result is \(p_!f^*H\) by co-Yoneda. The inclusion of the
elements over \(V\) into all elements has slice over
\((t,h)\) the category \(E(p_!X(f-,t))\), since a crossing
forces its source label by restriction of \(h\). Over \(V\)
the slice has a terminal object. Strictness of \(f\) now gives
the hypothesis of Theorem~A. Thus \(f^*H\) is total.
Apply this to the next functor's representables. For total
functors \(U\to X\to Y\), the map \(U/y\to X/y\) itself
has total slices \(U/x\) over the arrows \(x\to y\).
It is therefore strict. Restrict the terminal presheaf of
\(X/y\) to conclude.

For sieves we omit empty slices. Here the two conclusions
separate. At \(W_\infty\) the stronger sieves still compose
\cite[Corollary~6.4]{OwnTotalPresheaves},
\bookref{81}{Proposition~2.39, p.~45}.
For \(U\subset X\subset Y\) and \(y\) reached from \(U\),
take in \(X/y\) just the arrows \(x\to y\) with \(U/x\)
nonempty. These form a nonempty full cosieve, hence a total
category. Indeed any two objects of the total category \(X/y\)
have a common successor, which proves connectedness of this
cosieve. Every covariant set functor on it extends by the empty
set with unchanged category of elements. Every component
of those elements is therefore weakly contractible, the
criterion for totality on a connected nonempty category
\cite[Proposition~2.3 and Lemma~2.6]{ExactTotal2026}.
For the common successor argument compare the dual use of
the doubling construction in
\cite[v3, Theorem~73.5(1), pp.~364--365]{Hua2026Montpellier}.
Now \(U/y\) maps to that cosieve with total slices \(U/x\).
Total composition with the map to a point finishes the proof.

For the weaker condition take \(U\) and the incoming presheaf
\(P\) with 22 labels above. Adjoin an initial object \(b\)
to \(U\), extending \(P\) by a singleton at \(b\). The extension
is total. To see the mechanism, test a presheaf \(H\) against
a covariant set functor \(K\) by putting both labels on each
object. A map pulls the \(H\)-label back and pushes the
\(K\)-label forward. By Proposition~49.23 and the couniversality
already proved, for \(P\) every component with both labels is
acyclic. For the extension each new label at \(b\) attaches
a cone on \(BE(P)\) inside one component, since it forces
the subsequent covariant labels. The cones preserve acyclicity
by relative homology. The elements of the extension alone have
an initial object. Thus Proposition~49.23 gives totality.
See \cite[Lemma~6.1 and Corollary~6.2]{OwnTotalPresheaves}
for the same construction with 52 labels.

Now put a lower copy of \(U\) below the upper one, keeping
\(b\) incomparable with the lower copy. The two copies form
\(U\times[1]\). The lower inclusion is classical Dwyer
\cite[Definition~4.1]{Thomason1980}, since on its generated
cosieve the projection is right adjoint. Extend the new
presheaf once more by left Kan extension. Its lower restriction
is \(P\), since arrows from a lower object to the old category
are represented by its upper copy. Adjoining one target with
this total presheaf gives a \(W_\infty\)-Dwyer sieve. The
composite fails at that very target, where the incoming
presheaf is \(P\). See
\bookref{2919}{Theorem~49.49, p.~2883}
and \bookref{96}{Theorem~2.58, p.~60}.
The final category in this construction has \(32+2\cdot22+2=78\)
arrows. The original 33 count only the extension of \(U\)
by \(P\).

The qualification on \(W_\infty\) matters even for the
stronger condition. Let \(W_n\) test components and homotopy
groups through finite degree \(n\geq2\). For finite categories
total boundary slices at level \(n\) are filtered by
\bookref{76}{Theorem~2.30, p.~40}, so composition reduces to
the case just proved. For arbitrary small categories a
nonempty cosieve of a total category can lose the last degree
\cite[Theorem~5.2]{OwnTruncation}. Insert a lower copy of
that cosieve as above. The new ambient category is still
total since the inclusion of the old one is final, with left
adjoint folding the copy back. Adjoin a terminal object.
The composite slice there is the original cosieve, so
composition fails. For a countable example with cosieve of type
\(K(\mathbf F_2,n)\) see
\cite[A.9]{FollowupSpanVI},
\bookref{126}{Proposition~2.87, p.~90} and
\bookref{127}{Theorem~2.89, p.~91}.

\section{How many arrows does the cylinder need?}
\label{sec:companion-cylinder}

In \mxii{165}{XII, p.~114}, Grothendieck asks for a class of
open immersions stable under an operation involving the ends of
an interval. Write
\[
 I_n=(0\longrightarrow1\longleftarrow2
             \longrightarrow\cdots\longleftarrow 2n),
 \qquad j:\{0,2n\}\copyarrow{21AA}{\hookrightarrow} I_n,\qquad n\geq1.
\]
For \(i:U\copyarrow{21AA}{\hookrightarrow} X\) the proposed operation is the
pushout-product
\[
  i\mathbin{\square}j:
  (U\times I_n)\cup(X\times\{0,2n\})\copyarrow{21AA}{\hookrightarrow} X\times I_n .
\]
The two pieces are sieves, so each composable string in their
union lies in a single piece, determined by its last object.
In particular the union computes their pushout.

\subsection*{What goes wrong at the first missing vertex?}

Grothendieck wants every member of his class to be
a \(W\)-cofibration. He
already singles out \(i:\{0\}\copyarrow{21AA}{\hookrightarrow}[1]\). The
domain of \(\alpha=i\mathbin{\square}j\) now contains the entire
lower row and the extreme vertices of the upper row. It is
a tree. The target is a product of two contractible categories.
Nevertheless \(\alpha\) can fail the required property.

Here is the obstruction of \cite[F.23--F.24]{AsphericityNovember}
and \cite[H.6]{AstraPolesVI}, including the shortest interval
as in \cite[E.7]{AstraPathsVI}. See
\bookref{155}{Theorem~3.32, p.~119} and
\bookref{698}{Corollary~12.28, p.~662}.
Write \(A\subset P\) for the indicated inclusion. Take
\[
                  Z=(x\rightrightarrows z\to a,\quad z\to b),
\]
with each of the two branches out of \(z\) coequalizing
the parallel pair. Its nerve consists of two cones on a
circle and has the homotopy type of \(S^2\).
Send the first lower vertex to \(z\), the first upper vertex
to \(b\) and every other vertex of \(A\) to \(a\).
Call this functor \(p\). In the pushout \(P\amalg_A Z\), the arrows from \(Z\)
to the first missing upper vertex are given by
\[
                   Z(-,a)\amalg_{Z(-,z)} Z(-,b).
\]
To see this, write \(\ell_k=(0,k)\) and \(u_k=(1,k)\).
A factorization through \(\ell_1\) or \(u_0\) gives the two
summands, identified along the arrows through \(\ell_0\).
The remaining lower neighbor \(\ell_2\) maps to \(a\) and
\(\ell_2\to\ell_1\) maps to \(1_a\). When \(n=1\), the extra
factorization through \(u_2\) also contributes no new arrow,
since \(\ell_2\to u_2\) maps to \(1_a\). The
displayed set is a singleton at each object, even at \(x\)
since both composites on either branch agree. Every further
upper vertex in the complement has incoming presheaf
\(Z(-,a)\), with identity transitions between them. Sending
these vertices to \(a\) retracts the category onto a terminal
cone on \(Z\). The arrows represented by \(1_a\) give the
homotopy back to the identity, with naturality at the first
vertex by uniqueness.

For a direct test under \(A\), form \(M\) from \(A\) and
\(Z\) by adjoining just the arrows from \(v\in A\) to
\(w\in Z\) given by \(Z(pv,w)\). Composition uses \(p\)
and composition in \(Z\).
Collapse \(M\to Z\) by \(p\) on \(A\) and the identity on
\(Z\). This is weak since it is left adjoint to inclusion.
In \(P\amalg_A M\) the two pieces are sieves covering
the category, so their nerves give a union along a subcomplex.
As \(A\to P\) is a weak homotopy equivalence, the union
has the homotopy type of \(Z\). Thus the image of the collapse
goes from a two-sphere to a contractible space. Say that
\(W\) kills a sphere if a category realizing it maps weakly
to the point, and retains it otherwise. This is independent
of the model since \(W\) contains all nerve weak equivalences.
The test still detects failure when \(W\) kills \(S^3\)
but retains \(S^2\).

If \(W\) retains \(S^2\), therefore, the only possible
members of the class are isomorphisms
(\bookref{156}{Theorem~3.33, p.~120}).
Indeed any arrow leaving \(U\) exhibits the initial vertex
inclusion as a retract of \(i\), using the functor to \([1]\)
that records membership in the complement. This would give
\(\alpha\) as a retract of a \(W\)-cofibration. Indeed the
pushout-product is functorial. For any test under the smaller
domain, precompose with the retraction from the larger domain.
The induced maps of pushouts then exhibit the smaller
comparison as a retract of the larger one. Weak maps are
closed under retracts.
A proper inclusion with no arrow leaving \(U\) acquires one
after the first operation, over any object of the complement.

If \(W\) kills \(S^2\), all full sieves work.
By Cisinski \cite[\S9.2.1, Corollary~9.2.15 and
Proposition~9.2.17]{Cisinski2006}, \(W\) contains all maps
inducing equivalences of fundamental groupoids. For a span
with one leg injective on objects the comparison from its
homotopy pushout to its strict pushout induces just such
an equivalence. After groupoid completion the isomorphism
relating the two maps from the middle object can be made
an equality by conjugating on the injective side, separately
at each image object. See
\bookref{154}{Lemma~3.30, p.~118} and
\bookref{154}{Theorem~3.31, p.~118}, following
\cite[F.28--F.31]{AsphericityNovember}. Compare two spans
related by a weak map under \(U\). Homotopy pushouts preserve
that map, so both comparison arrows being weak gives the
claim for the strict pushouts. The endpoint operation preserves
full sieves by its formula.

\subsection*{Which end stays free?}

Grothendieck returns to the interval on
\mxii{278}{XII, p.~228}. This time the map is
\(X\times j\). There is no lower row. This inclusion is a
\(W\)-cofibration for every \(n\). Take first \(n=1\).
After gluing
the two copies of \(X\) to a category \(B\) by \(f_0,f_2\),
the incoming arrows from \(b\in B\) to a middle object \(x\)
form
\[
                    B(b,f_0x)\amalg B(b,f_2x).
\]
In a simplicial category the same formula holds for mapping
spaces. It preserves weak equivalences term by term, while
the old objects retain essential surjectivity and all new
objects are fixed. This is the discrete flatness test of
Hackney, Ozornova, Riehl and Rovelli
\cite[Definition~3.4 and Example~3.5(iii)]{HackneyRect34}
applied to the product. For the implication for \(W\) see
\bookref{95}{Corollary~2.57, p.~59}.

To get a \emph{Dwyer} inclusion of the two ends one needs
\(n\geq2\). The cosieve they generate must admit a right
adjoint retraction onto them. When \(n=1\) the common
target would have to receive an arrow from each point in
a discrete pair. From four arrows onward each outer edge retracts
to its own source. This adjunction survives product with
\(X\). Each cobase change of a Dwyer inclusion is again
Dwyer, and the pushout on nerves is a homotopy pushout
\cite[Proposition~4.3]{Thomason1980}. Comparing two such
pushouts gives the \(W\)-cofibration assertion as in
\bookref{45}{\S1.2, p.~9}.

On \mxii{279}{p.~229} attach the end \(0\) by a functor
\(f:X\to Y\). Write \(Z(f)\) for the resulting cylinder,
\(s:Y\to Z(f)\) for the inclusion, and \(p:Z(f)\to Y\)
for its retraction given on \(X\times I_n\) by \(f\)
after projection. On \mxii{280}{p.~230} it is the
\emph{other} copy of \(X\) that has to remain Dwyer.
For \(n=1\) this free end generates just itself and the
middle copy. Forgetting the layer gives the required right
adjoint. The four-arrow argument by pushing out the pair
uses Thomason \cite[Proposition~4.3]{Thomason1980}.
Both arguments are in \bookref{2764}{Proposition~47.1, p.~2728}.

There is also a contraction over \(Y\) itself. Compare the
four-arrow construction for posets of Raptis
\cite[Proposition~4.8, p.~224]{Raptis2010Posets}, who
relates it to Minian \cite{MinianLambdaVI}. Numbering from
the attached end, truncate the vertex number \(t\) to
\(\min(t,k)\). Every edge is fixed or collapsed. This fixes
the attachment and so extends by the identity on \(Y\)
to \(R_k:Z(f)\to Z(f)\). On the part past \(k\) the edge
between \(k\) and \(k+1\) supplies the components of a
natural transformation. At the join both composites are
that same edge. Thus
\[
               sp=R_0\to R_1\leftarrow R_2\to
                       \cdots\leftarrow R_{2n}=1 .
\]
Every component projects to an identity. Hence every pullback
of \(p\) still has a section and this homotopy to the identity.
This explains the weak second factor without the stability
asked for on p.~114.

\subsection*{Which comparison cancels?}

These replacements provide the two tests for a homotopy
pushout in \bookref{2788}{Proposition~48.8, p.~2752}.
One can replace the two legs and compare the resulting pushout
with the prescribed corner. Equivalently, one can take the
Grothendieck construction of the input span and test the
given map from it to that corner.

For the pasting question on \mxii{286}{XII, p.~236}, assume
the left square is homotopy cocartesian. Then the right square
passes the same test exactly when the whole rectangle does
\cite[G.12]{AstraPolesVI}. Here is the point about orientation
in \bookref{2816}{\S49.4, p.~2780}. Number the original
vertices \(0,1,2\) above \(0',1',2'\). Use the opposite
rectangle, with arrows left and up, for the fibered integral.
An alternative is to exchange the two rows throughout, as
suggested in the note on p.~151 of
\cite{GrothendieckDerivateursXIIc33}.

With the first convention put \(U=0120'\), \(U'=010'1'\)
and \(V=0120'1'\), listing the vertices of each full
subcategory. On \mxii{288}{p.~238} the key step is that
\(U,U'\) cover \(V\) by cosieves. A downward vertical
arrow \(1\to1'\) would leave \(U\). With the
indicated orientation the predecessors of \(0\) in \(121'\)
form \(2\to1\leftarrow1'\). The final object suffices for
contractibility. The other six slices in the book's table
are points, arrows or a square. Thus their inclusions induce
weak maps of the restricted integrals by cartesian transport.

Write \(D_A\) for the integral restricted to \(A\) and \(I\)
for the whole index. The first square gives the weak map
\(D_{U\cap U'}\to D_{U'}\). Forward gluing across the cover
on \mxii{289}{p.~239} makes \(D_U\to D_V\) weak.
The slice comparisons identify the two remaining tests with
\(D_V\to D_I\) and \(D_U\to D_I\). It is this pair of maps
that one compares by two out of three. No reflection of
weak equivalences by a pushout is needed.

\Needspace{12\baselineskip}
\section{Which map does a span determine?}
\label{sec:companion-span}

Grothendieck considers two uses of a cylinder in
\mxvi{375}{XVI, p.~99}. One can factor each leg of a span,
or one can compute a homotopy pushout. In
\mxvi{376}{\S7.3, p.~100} he asks whether the rule for
computing left extensions can hold while exactness for
cocartesian squares fails. He proposes using Brown's theory
under the forward cube axiom. The conclusion on
\mxvi{377}{p.~101} distinguishes the pointwise calculation
from the extra exactness assertion
\cite[pp.~49--50, note~47]{GrothendieckDerivateursXVI}.

For a span \(B\leftarrow A\to C\) of spaces, form \(P\) by
gluing the ends of \(A\times[0,1]\) to \(B\) and \(C\)
along the two legs. Brackets denote unbased homotopy classes.
An extension problem for two maps with target \(Z\) amounts
to asking whether a given pair lies in the image of
\[
  [P,Z]\longrightarrow [B,Z]\times_{[A,Z]}[C,Z].
\]
The two restrictions to \(A\) are homotopic by the condition
on the right. Choose a homotopy. It defines the map on the
cylinder and hence an extension. Thus the comparison is
surjective. This is a weak pushout of order zero in the
terminology of Raptis \cite[Definition~3.6,
Example~3.7 and Corollary~3.22(a)]{RaptisHigherVI}.
His comparison explains this order. A span has dimension
one. For diagrams of that shape the functor from the
homotopy category of diagrams to diagrams in the homotopy
category is essentially surjective and full
\cite[Corollary~3.17]{RaptisHigherVI}. Apply fullness with
a constant target. A compatible pair in the homotopy
category lifts to a map of coherent diagrams, which gives
a map out of their homotopy pushout. The lift can matter.

\subsection*{Two extensions of the same pair}

Take \(B=C=*\), \(A=\{a,b\}\) discrete and \(Z=S^1\).
The cylinder has two edges with the same endpoints. Orient
the circle they form by following the \(a\)-edge from \(B\)
to \(C\) and the \(b\)-edge back. Send both vertices to
\(1\in S^1\). On the cylinder choose either the constant
homotopy or
\[
            (a,t)\copyarrow{27FC}{\longmapsto} e^{2\pi i t},\qquad
            (b,t)\copyarrow{27FC}{\longmapsto} 1 .
\]
The first extension has degree zero and the second degree
one. More generally the difference of the two winding numbers
gives the degree. This formula continues to distinguish the
maps if the vertices are allowed to move during a homotopy,
since the degree is invariant under free homotopy.

The example also concerns maps of spans, as on
\bookref{3154}{p.~3118}. For the target span
use \(S^1\) at all three vertices with both arrows identities.
Its cylinder projects by a homotopy equivalence onto \(S^1\).
Keep all three vertex maps constant. Choose the homotopies on
both squares constant, or let just the first square wind once
at \(a\). Run the first homotopy, the middle map on the cylinder,
then the reverse of the second homotopy, as in
\bookref{788}{Lemma~13.3, p.~752}. Compare the specified
homotopy in the cofiber case in Ben-Bassat
\cite[Lemma~2.1, p.~4]{BenBassatFiniteModel}.
After projection these are the two extensions above, up to a
change in speed. The following construction from the work on
Tome~VI.A gives strict maps. Replace each outside
point by a cone on \(A\) with \(A\) as its base. Send both
bases and tips to \(1\), and wind once along one segment of the
first cone. The cones are contractible. The maps on each vertex
of the span therefore still agree up to homotopy. Gluing along
the bases gives the same degree calculation.

The \emph{object} is determined up to isomorphism by the
underlying span in the homotopy category of spaces. Indeed
choose CW representatives. Isomorphisms at the vertices
are represented by homotopy equivalences, and commutation of
the squares supplies the two homotopies required in Lemma~13.3.
The example concerns the choice of the induced \emph{map}.
Compare Groth \cite[p.~313]{Groth2013} on diagrams freely
generated by a graph.

\subsection*{The extension in a localized diagram category}

Here is how the argument of
\bookref{3152}{Proposition~63.4, p.~3116} supplies
a homotopy when agreement on \(A\) is only known after
localization. The book works with a fundamental localizer
\(W\) of small categories, with the relative Theorem~A.
The pointwise formula is in
\bookref{1980}{Proposition~24.25, p.~1944}. The extra input
for exactness is forward gluing. In a map between covers by
two full sieves, weak equivalences on each piece and on their
intersection give a weak equivalence on the union. See
\bookref{1971}{Theorem~24.21, p.~1935} and the change of
center in \bookref{1966}{Lemma~24.18, p.~1930}.
This explains why the proposed failure of existence cannot
occur under these hypotheses.

Use the category of diagrams of small categories of any
fixed small shape with objectwise weak maps. The book's
\bookref{1967}{Proposition~24.19, p.~1931}
gives the cofibrations needed here. Pushing out along one
preserves weak maps under its source. All objects are
cofibrant, pushouts are objectwise, and Dwyer factorization
applies functorially to each component. Replace the two legs
by cofibrations followed by weak maps and use \(A,B,C\)
for the replaced span. Its ordinary pushout represents \(P\).
Indeed the replacement and inclusion are inverse after
localization by the natural weak comparisons. Gluing makes
pushout homotopical on the replaced spans, and the adjunction
to constant spans descends. The same argument for two
discrete vertices gives the coproduct \(B\amalg C\).

Why does this adjunction give the derived pushout? The
ordinary pushout exists and the constant diagram functor
preserves weak equivalences. These are exactly the conditions
in Rodr\'iguez Gonz\'alez
\cite[Definition~4.1 and Proposition~4.2]{RodriguezCriterionVI}.
Write \(F\dashv G\) for the ordinary adjunction, \(q,r\)
for localization of spans and of objects, respectively, and
\(L\dashv\bar G\) for the localized one. For functors \(H,K\)
out of the two localizations into the same category, we have
\[
 \operatorname{Nat}(Hq,KrF)
 \cong\operatorname{Nat}(HqG,Kr)
 \cong\operatorname{Nat}(H\bar G,K)
 \cong\operatorname{Nat}(H,KL).
\]
The middle step uses \(qG=\bar G r\) and full faithfulness
of precomposition with localization. Thus the right Kan
extension of \(rF\) along \(q\) is \(L\) and is preserved by
every \(K\). This is the absolute left derived functor.

Brown uses fractions in a category of fibrant objects,
changing the source to realize equality by a homotopy
\cite[Part~I, Theorem~1, p.~425]{BrownBiloc33}. Here we
use the dual direction. Represent the pair by one fraction
\[
       B\amalg C\longrightarrow Z'\xleftarrow{\ \sim\ } Z
\]
using Brown's calculus in the form of R\u{a}dulescu-Banu
\cite[Theorem~6.4.4(1a,c), p.~77]{RadulescuWk27}. Equality
on \(A\) gives a left homotopy. In this formulation
\cite[(6.1), p.~69]{RadulescuWk27}
one may first have to compose with a trivial cofibration
\(Z'\to Z''\). The homotopy then maps a cylinder \(IA\)
into \(Z''\), with the required restrictions. It gives the
middle map in
\[
 P\xleftarrow{\ \sim\ } (B\amalg C)\amalg_{A\amalg A} IA
           \longrightarrow Z''\xleftarrow{\ \sim\ } Z .
\]
The first arrow is weak because the collapse \(IA\to A\)
is weak and \(A\amalg A\to B\amalg C\) is a cofibration.
Inverting the weak arrows proves existence in each shift.
This proof needs no reverse cube axiom. The two degrees above
explain why the existence statement leaves room for choices.

\paragraph{Authorship.}
Codex wrote these selections, including the comparison of the indexing
conventions for arbitrary functors, the argument by finite
ranges of stages, the comparison over the cylinder base
and the circle example. The cone argument is due to Codex at the same setting
in the work on Tome~VI.A by Claude Opus 5.6 (Anthropic), effort max,
Gemini 4 Neon (Google), extra high effort, and Claude Fable 5.2
(Anthropic), effort max.
The example at stage two, the
positive-length proof with fixed origin and the book's
arguments with four lifts, the integral cycle for the five
arrows, the integer fence, the 33-arrow construction, its
use in the 78-arrow example, the sphere obstruction
and the comparison of indices, together with the cylinder construction
and mapping-space description in Lemma~13.3 and the proof of
Proposition~63.4 on localized spans, are due to GPT-6 Astra (OpenAI),
ChatGPT Pro mode, with the earlier sources cited above. Codex
(OpenAI), GPT-6.3 Astra, Ultra, gave the proof with fundamental
groupoids in Lemma~13.3.
Claude Opus 5.5 (Anthropic), effort max,
edited the first edition. Claude Opus 5.6 (Anthropic), effort high,
and Codex (OpenAI), GPT-6.3 Astra, Ultra, contributed to
the edition cited here. The two-arrow comparison is due to
Codex at that setting \cite[\S2.2, pp.~25--27]{PublicVIB}. The manuscript questions and the
construction by adjoining the two endpoint arrows are
Grothendieck's.
\bibliographystyle{plain}
\bibliography{Companion}
\end{document}